\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=233mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Perfect powers in flag counts]{Perfect powers in flag counts beyond\\ the small ranks of appearance}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.perfect-powers-flag-counts}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={Perfect powers in flag counts beyond the small ranks of appearance},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, VII}}
\begin{document}
\begin{abstract}
For every nontrivial flag other than a point or hyperplane, we
delete the primes already present at specified smaller indices
from the Gaussian multinomial coefficient. The part that remains
is greater than one and is never a square. Assuming the positive
Nagell--Ljunggren classification in the December 2026 Beal preprint,
it is never a perfect power. We give the resulting list of
perfect-power flag counts over finite fields and record the consequence for the proper
prime-power case identified by Jones and Sezer.
We also give a criterion for several disjoint factors to retain
their multiplicities and obtain small-multiplicity results for signed
homogeneous specializations under a separate height input.
We give unconditional square obstructions at large prime ranks
and at twice-prime ranks for classes of rational parameters. Under rational
$abc$, when the last $H\ge c\log\log\log d$ ranks are above both
half the dimension and every increment, all but $o(H)$ of them
supply a prime of valuation one. The product of simple primes then
accounts for asymptotically all the logarithmic weight after
deletion through $d-H$. In prime dimensions at least seven,
one arbitrary flag per dimension gives independent square
classes, even after independent lower-rank changes. For arbitrary
rational parameters a binary carry criterion gives independent
classes on a sequence selected from dyadic intervals. Under a
quantitative number-field input, flag values at any fixed
nontorsion algebraic base in all large dimensions generate a
free direct summand. Over the full cyclotomic extension of the
rationals we determine the simultaneous radical degrees.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, VII}{Perfect powers in flag counts}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
An integer can cease to be a perfect power because of a single
prime. In a quotient of products of geometric sums it matters
whether this prime survives cancellation. We shall keep track of
the first index at which each prime appears and ask what remains
when all primes of small first index are removed.

For a prime power $q$ and an integer $d\ge3$ the number of points in
projective $(d-1)$-space over $\mathbb F_q$ is
\[
                  U_d(q)=1+q+\cdots+q^{d-1}.
\]
Jones and Sezer~\cite[Theorems 1.1--1.2 and Section 13.2]{JS} ask
whether $U_d(q)=p^e$, with $p$ prime and $e>1$, occurs only at
$U_5(3)=11^2$. This is their case (B5). They already explain why a
Nagell--Ljunggren classification would suffice.

For a Grassmannian the count is a Gaussian binomial coefficient.
Luca~\cite[Theorem 2.1]{Luca} excluded perfect powers for the
interior coefficients. His Theorem~1.1 treats products of Lucas
terms up to a factor supported on primes of small rank of appearance.
We use his largest-prime argument for a block of indices and track
several factors simultaneously. For a flag in odd dimension the passage to a terminal
block can leave one additional index after rank deletion. We also seek several primes whose multiplicities are at
most two. This second question makes sense even when the multiplicities
are relatively prime.

\subsection{Notation and main results}
For all integers $q$ with $|q|\ge2$ use the displayed geometric
sum to define $U_j(q)$ for every $j\ge1$. For $q\ge2$ put $L_0(q)=1$ and $L_j(q)=\prod_{i=1}^j U_i(q)$.
Throughout, take $d\ge3$ and let $\mathbf d=(d_1,\ldots,d_s)$
be a composition of $d$ with $s\ge2$,
all $d_i\ge1$. Write
\begin{equation}\label{flag}
 F_{\mathbf d}(q)=\frac{L_d(q)}{\prod_{i=1}^s L_{d_i}(q)},\qquad
 m=\max_i d_i,\qquad k=\min\{d-m,\lfloor d/2\rfloor\}.
\end{equation}
For a finite field this counts chains of subspaces with dimensions
$d_1,d_1+d_2,\ldots,d_1+\cdots+d_{s-1}$. Indeed, one chooses the
subspaces successively in the quotient by the preceding one. Counting
ordered bases and cancelling gives~\eqref{flag}. We call the case
$m=d-1$ projective. The value is symmetric in the increments.
Lemma~\ref{rank} proves integrality for arbitrary integer $q\ge2$
and shows that this integer is coprime to $q$.

For a prime $\ell\nmid q$, denote by $\rho_q(\ell)$ the least positive
$j$ with $\ell\mid U_j(q)$. For a positive integer $W$ coprime to $q$ put
\[
  W_{>k}=\prod_{\substack{\ell\mid W\\\rho_q(\ell)>k}}
                \ell^{v_\ell(W)}.
\]
Here $v_\ell$ is the prime valuation normalized by $v_\ell(\ell)=1$.
Thus deletion removes the entire power of every prime of rank at
most $k$.
A perfect power here is $Y^e$ with integers $Y,e\ge2$.

\begin{hypothesis}[Positive Nagell--Ljunggren classification]\label{nl}
For $q\ge2$, $j\ge3$, $Y,e\ge2$ the solutions to $U_j(q)=Y^e$ are
\[
             (q,j,Y,e)=(3,5,11,2),\quad(7,4,20,2),\quad(18,3,7,3).
\]
\end{hypothesis}
\paragraph{Scope of the OpenAI assumptions.}
We assume the positive classification of OpenAI
\cite[Corollary~8.2]{Beal} for the general perfect-power assertions of
Theorem~\ref{thm:flags}, Proposition~\ref{prop:block} and
Corollaries~\ref{classification} and~\ref{group}. We do not invoke
Beal's assertion on sums of three perfect powers. The Lean guide
\cite{Lean} describes a separate proof of that assertion and its
equal-exponent consequence. We take neither the repunit results
of~\cite[\S8]{Beal} nor the spectral estimates as certified by that
formalization.

The square exclusions in Theorem~\ref{thm:flags} and
Theorem~\ref{th:parity} are independent of these inputs.
For the square case we use Ljunggren's
theorem~\cite{Ljunggren}, in the signed form recorded by Bennett
and Levin~\cite[Proposition 1]{BL}. For $|q|>1$ and $j>2$, the
only squares $U_j(q)=Y^2$ with $Y>0$ occur at $(q,j)=(3,5)$
or $(7,4)$. In particular there is no negative base. The square
arguments below use only this classical input.

\begin{theorem}\label{thm:flags}
Suppose $d\ge3$ and $m\le d-2$. For every $q\ge2$ the integer
$F_{\mathbf d}(q)_{>k}$ is greater than one and is not a square.
Under Hypothesis~\ref{nl} it is never a perfect power. Moreover, if $c$ is a positive rational number supported on primes
of rank at most $k$ and $cF_{\mathbf d}(q)$ is integral, then
$(cF_{\mathbf d}(q))_{>k}=F_{\mathbf d}(q)_{>k}$. The same
exclusions hold for the full integer $cF_{\mathbf d}(q)$.
\end{theorem}

\begin{corollary}\label{classification}
Under Hypothesis~\ref{nl}, all the perfect powers among
\eqref{flag} are projective. The complete list, up to order of the
increments, is
\[
\begin{array}{cccc}
 q & \mathbf d & F_{\mathbf d}(q)&\text{finite field}\\\hline
 3 &(4,1)&121&\text{yes}\\
 7 &(3,1)&400&\text{yes}\\
 18&(2,1)&343&\text{no}.
\end{array}
\]
The list of squares is unconditional.
\end{corollary}
For example, $F_{(3,1,1)}(3)=40\cdot121=4840$. At $k=2$ the
part retained is $605=5\cdot11^2$. Raising the cutoff to four removes
the prime $5$ as well and leaves a square. Thus one cannot in general
delete all primes of rank below $d$.

Section~\ref{sec:terminal} lets the deletion cutoff vary
independently of $k$. Theorem~\ref{th:parity} gives an
unconditional result for two classes of rational bases.
Theorem~\ref{th:mass} uses rational $abc$ alone and replaces
a single obstruction by almost one surviving simple prime
per terminal rank, uniformly in the composition and both bases.
Section~\ref{sec:sum} studies powers of products across dimensions.
Theorem~\ref{t:primefamily} uses the classical square theorem
for independence modulo squares. Theorem~\ref{t:binary}
adds a different test for rational bases using the parity of
carries at powers of two. Theorem~\ref{t:allflags} uses
the moving-degree input~\eqref{e:fields} for the full range.
Corollary~\ref{c:kummer} concerns the resulting division fields.

\subsection*{Relation to earlier and concurrent work}
For products of consecutive Lucas terms see Luca and
Shorey~\cite{LSh}. The equation allowing a factor supported in
ranks up to $k$ is explicit in~\cite[Main Theorem~1.1]{Luca}.
Indeed, if the retained part of a block were an $e$th power,
the discarded part would give exactly such a factor, after
passing to a prime divisor of $e$. The passage from a terminal
block to a flag needs only a coprimality observation at the
odd-dimensional boundary, given below. We include the block
proof to specify the exceptional indices. The projective case
uses the implication identified in~\cite{JS}. A separate object
of study here is the simultaneous retention of several factors
with their individual multiplicities, including for signed
homogeneous parameters.

\subsection{Proof strategy and dependencies}
The largest prime dividing a block of consecutive indices isolates a
factor with prime-power index. This is the mechanism in Luca's proof.
We give a sufficient condition that works simultaneously at other
primes. We check the small exceptional indices after deleting \emph{all}
low ranks. If every increment is below $d/2$, any additional
index outside the block contributes a coprime factor. The first estimates on small multiplicities use either
\cite[Theorem 8.1]{Beal} or the explicitly restated homogeneous
estimate of Article~III, Theorem~1.1~\cite{III}. These inputs are
independent of the proof of the square assertion.

\section{Factors that retain their valuations}
The relevant condition on a factor is stronger than divisibility.
We need every prime of that factor to have exactly the same
multiplicity in the larger product. For ranks greater than the length of the block, at most one
index in it can carry the prime. A geometric sum then determines
whether its multiplicity can increase at that index.

For use with signed and rational parameters let $A>|B|>0$ be coprime
integers and put
\[
 U_j=U_j(A,B)=\frac{A^j-B^j}{A-B},\qquad L_j=\prod_{i=1}^j U_i.
\]
All $U_j$ are positive and coprime to $AB$. For $(A,B)=(q,1)$ these
are the original terms. For $(A,B)=(|q|,-1)$ they are the absolute
values of the corresponding terms at negative $q$. Use the rank
$\rho(\ell)$ defined by this sequence and the same deletion notation.
The homogeneous quotient $F_{\mathbf d}(A,B)$ is the right side
of~\eqref{flag} formed with these $L_j$. For $\ell\nmid AB$,
$\operatorname{ord}_\ell(A/B)$ denotes the multiplicative order of
$AB^{-1}$ modulo $\ell$.

\begin{lemma}\label{rank}
For every prime $\ell\nmid AB$ we have
\[
 \rho(\ell)=
 \begin{cases}
  \ell,&\ell\mid A-B,\\
  \operatorname{ord}_\ell(A/B),&\ell\nmid A-B,
 \end{cases}
 \qquad
 \ell\mid U_j\quad\Longleftrightarrow\quad \rho(\ell)\mid j .
\]
Every homogeneous quotient~\eqref{flag} is an integer coprime to $AB$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{rank}]
For $\ell\mid A-B$ we have $U_j\equiv jB^{j-1}\pmod\ell$. Otherwise
division by $A-B$ is permitted and the claim follows from the
multiplicative order. For integrality, factor
$U_j=\prod_{h\mid j,\,h>1}\Phi_h(A,B)$, with $\Phi_h$ the homogenized
cyclotomic polynomial. The exponent of the formal factor at $h$ in
\eqref{flag} is
$\lfloor d/h\rfloor-\sum_i\lfloor d_i/h\rfloor\ge0$.
Coprimality follows by reduction at every prime dividing $AB$.
\end{proof}

For the block arguments in this and the next section take $k$ to
be any integer with $2\le k\le d/2$ and write
\[
 I=\{d-k+1,\ldots,d\},\qquad D=\prod_{i\in I}i,\qquad
 T=\prod_{i\in I}U_i .
\]
For a prime $r>k$ dividing $D$, there is a unique $i_r\in I$
divisible by $r$. Put $a_r=v_r(i_r)$ and $h_r=i_r/r^{a_r}$.
Call $r$ admissible if no prime divisor of $h_r$ is $1$ modulo $r$.

\begin{lemma}[Simultaneous isolation]\label{isol}
For every admissible $r$, the factor $U_{r^{a_r}}$ divides $T_{>k}$
and is coprime to the quotient. For different admissible primes
the factors are relatively prime. The greatest prime $P$ of $D$ is
always admissible.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{isol}]
Write $u=r^{a_r}$. If $\ell\mid U_u$, Lemma~\ref{rank} gives
$\rho(\ell)=r^c$ for some $1\le c\le a_r$. This is greater than
$k$ and divides only $i_r$ in $I$. Either $\ell=r$ or
$\ell\equiv1\pmod r$, so $\ell\nmid h_r$. Since $A^u\equiv B^u$
modulo $\ell$,
\[
 \frac{U_{i_r}}{U_u}
     =\sum_{b=0}^{h_r-1} A^{u(h_r-1-b)}B^{ub}
     \equiv h_rB^{i_r-u}\not\equiv0\pmod\ell .
\]
Hence $v_\ell(T_{>k})=v_\ell(U_u)$. Ranks which are powers of
distinct primes cannot coincide. Finally, the $k$ integers in the block are all greater than
$k$. Sylvester's theorem~\cite{Syl} therefore gives $P>k$, as in
Luca's argument~\cite[proof of Theorem~1.1]{Luca}. Every prime dividing $h_P$
is strictly smaller than $P$, which verifies admissibility.
\end{proof}

The extra primes can matter. In the interval $\{34,35\}$ the
largest prime is $17$. Both $5$ and $7$ are also admissible,
even though they occur in the same index. Thus all three factors
$U_5,U_7,U_{17}$ survive with their multiplicities.

\section{The exceptional indices after deletion}
Apply the isolation lemma first to the largest prime of the block.
For the exceptional geometric sums allowed by Ljunggren's theorem
or Hypothesis~\ref{nl}, a second factor must supply the obstruction.
In each such case we exhibit a surviving prime of multiplicity one.
The short list of intervals below can be checked by hand.

\begin{proposition}\label{prop:block}
For $A=q\ge2$, $B=1$ and $2\le k\le d/2$ the integer
$T_{>k}$ exceeds one and is not a square. Under Hypothesis~\ref{nl}
it cannot be a perfect power.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:block}]
By Lemma~\ref{isol}, $U_{P^{a_P}}>1$ is an isolated factor. If the
product after deletion were an $e$th power, the factor would itself be
an $e$th power. Since $P>k\ge2$ the index is odd. The classical
square theorem leaves only $(q,P^{a_P})=(3,5)$. For the assertion
about general powers Hypothesis~\ref{nl} adds only $(18,3)$.

\smallskip\noindent\emph{Base eighteen.}
Here $k=2$ and $D$ is a product of two consecutive integers, with
largest prime $3$ and $v_3(D)=1$. Both integers exceed two. The odd
one must be $3$ and the other must be $4$. Since $18^2+1=5^2\cdot13$
and $18^2\equiv-1\pmod{13}$, the prime $13$ has rank four and
multiplicity one in $U_4=(18+1)(18^2+1)$. It survives deletion, ruling
out every exponent $e\ge2$.

\smallskip\noindent\emph{Base three and two terms.}
Now $P=5$, $v_5(D)=1$ and $k=2$. If $3\mid D$, use $U_3=13$.
The rank of $13$ is three. The unique multiple $i$ of three in $I$
has $13\nmid i$, as $P=5$. Reduction of $U_i/U_3$ as in
Lemma~\ref{isol} shows that $13$ occurs exactly once. Otherwise
$D=2^b5$ for some $b$, so the odd index must be five, adjacent to a
power of two. The indices are $4,5$. Here $5$ has rank four and
$v_5(U_4)=v_5(40)=1$.

\smallskip\noindent\emph{Base three and at least three terms.}
We have $k=3$ or $4$. Exactly one index is divisible by five.
Choose three consecutive terms of the interval including that index.
The other two have all prime factors in $\{2,3\}$ and differ by
one or two. Consecutive such integers have maximum at most nine.
Indeed, apart from a pair involving one, coprimality forces a power
$3^b$ adjacent to a power of two. For odd $b>1$ the numbers
$3^b-1$ and $3^b+1$ have odd factors greater than one, by dividing
respectively by two and four. For even $b$ the plus sign gives two
modulo eight. For the minus sign the two factors $3^{b/2}\pm1$ must
both be powers of two differing by two, hence two and four.
The case $b=1$ is immediate. For distance two, two odd terms must
be powers of three, necessarily one and three. Two even terms reduce
to the consecutive case after division by two. Thus the maximum of
the chosen pair is at most eighteen and $d\le21$.

For clarity the entire short check in this range is
\[
\begin{array}{ccl}
 k & 2k\le d\le21 & d\text{ with } P=5,\ v_5(D)=1\\\hline
 3 & 6\le d\le21 &6,\ 10\\
 4 & 8\le d\le21 &\varnothing.
\end{array}
\]
Here are the details. Removing the integers divisible by
$7,11,13,17,19$ from $[4,21]$ leaves consecutive runs
$[4,6]$, $[8,10]$, $\{12\}$, $[15,16]$, $\{18\}$ and $\{20\}$.
Only the first two runs have length at least three and neither
has length four. Each contains exactly one multiple of five, whose
valuation at five is one. In each surviving interval exactly one index is
a multiple of four, respectively four or eight. The prime five has
rank four and occurs once in $U_4$ and in $U_8=U_4(3^4+1)$.
This completes the proof.
\end{proof}

\section{Passage to flags and projective groups}
There are two ways to separate the top indices from the
denominator in~\eqref{flag}. A large increment cancels an initial
segment of the numerator exactly. When every increment is small,
a single rank above half the dimension occurs just once in the
entire numerator. We restore $k$ to its value in~\eqref{flag} and give the argument in both cases, including
the odd-dimensional boundary.

\begin{proof}[Proof of Theorem~\ref{thm:flags}]
First suppose $d\ge4$, so $k\ge2$. If $m\ge d/2$, cancel one
factor $L_m$. The product left in the numerator is exactly $T$.
Every remaining denominator index is at most $d-m=k$. Consequently
\[
                      F_{\mathbf d}(q)_{>k}=T_{>k}.
\]
Proposition~\ref{prop:block} applies.

Suppose $m<d/2$. Now $k=\lfloor d/2\rfloor$. Every denominator
index is at most $k$, as is every index omitted from the numerator
on removing the initial product $L_k$. These factors have no primes
of rank greater than $k$. If $d=2k$ the remaining numerator is
exactly $T$. If $d=2k+1$ it is $U_{k+1}T$. In the latter case
every retained prime of $U_{k+1}$ has rank dividing $k+1$ and
greater than $k$, hence rank $k+1$. Its next possible index is
$2(k+1)>d$. Therefore
\[
 F_{\mathbf d}(q)_{>k}=(U_{k+1})_{>k}\,T_{>k},\qquad
 \gcd((U_{k+1})_{>k},T_{>k})=1 .
\]
An $e$th power on the left would force $T_{>k}$ to be an $e$th
power. Proposition~\ref{prop:block} gives both conclusions in
their respective ranges of hypotheses.

For $d=3$ the only nonprojective composition is $(1,1,1)$ and
$k=1$. The product is $U_2U_3$ with $U_3-qU_2=1$. No prime is
removed. The term $U_3$ is never a square, and its sole possible
perfect power under Hypothesis~\ref{nl} occurs for $q=18$. Then
$U_2=19$ occurs to multiplicity one. Finally, for $\rho_q(\ell)>k$ one has
$v_\ell(cF_{\mathbf d}(q))=v_\ell(F_{\mathbf d}(q))$. If the
integral multiple were an $e$th power then each of these valuations
would be divisible by $e$. Multiplying the retained prime powers
would give an $e$th power greater than one, which has already been
excluded in the respective cases.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{classification}]
For $m=d-1$ the remaining increment is one and the quotient equals
$U_d(q)$. Apply the square classification or Hypothesis~\ref{nl}
and note that eighteen is not a prime power. Theorem~\ref{thm:flags}
excludes all other compositions.
\end{proof}

\begin{corollary}[Negative integral parameters]\label{stmt:r6:14}
Let $q\le-2$ and let $\mathbf d$ be nonprojective. The absolute
value of the Gaussian multinomial after deletion at the same cutoff
$k$ exceeds one and is not a square.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:14}]
Use $A=|q|$, $B=-1$ throughout Lemma~\ref{isol} and the flag
argument. For odd $j\ge3$ the factor $U_j(A,B)=(A^j+1)/(A+1)>1$
is $U_j(q)$ and is never a square by~\cite[Proposition 1]{BL}.
For $d\ge4$ the isolated factor has odd index $P^{a_P}$ when
$m\ge d/2$, and odd index $P$ otherwise. Its nonsquareness
therefore persists after deletion. For $d=3$, $U_2(A,B)=A-1$ is
coprime to $U_3(A,B)=A^2-A+1$ and $k=1$, so no prime is deleted.
\end{proof}

\begin{corollary}[Jones--Sezer, case (B5)]\label{group}
Assume Hypothesis~\ref{nl}. The only projective degree
$U_d(q)=p^e$ for a finite field, $d\ge3$, $p$ prime and $e\ge2$,
is $121$. In case (B5) the group is $\mathrm{PSL}_5(3)$ and
the point and hyperplane stabilizers represent its two classes
of $11$-complements.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{group}]
A $p$-complement is a subgroup of order prime to $p$ and index
a power of $p$. The numerical statement follows from Corollary~\ref{classification},
since $400$ has two distinct prime factors. The group in
\cite[Theorem 1.1]{JS} lies between $\mathrm{PSL}_5(3)$ and
$\mathrm{P}\Gamma\mathrm{L}_5(3)$. They coincide since $(5,3-1)=1$
and the field has no nontrivial automorphism. The order of three
modulo eleven is five. Thus only $3^5-1$ in the general linear group
order contributes to the $11$-part, and this part is $121$.
Both stabilizers have index $121$ and order prime to eleven.
They are exchanged by inverse transpose. They are not conjugate
inside the group since the stabilizer of a line preserves no
hyperplane. Indeed a hyperplane containing the line would project
to a proper nonzero invariant subspace for the full group on the
quotient, and a complementary hyperplane is moved by a shear into
the line. Exhaustion of the classes is~\cite[Theorem 1.2]{JS}.
\end{proof}

\section{Several primes of small multiplicity}
The previous sections use an isolated factor to rule out a square
or a power. To count several primes one must also prevent a prime
from being counted at two indices. We do this in two ways, using
disjoint factors for the one-base estimate and exact orders for
the homogeneous estimate.

For $W>0$ let $\omega_{1,2}(W)$ count the distinct primes with
multiplicity one or two. Return to the homogeneous notation of
Lemma~\ref{rank}. Use $k$ as in~\eqref{flag}, with $k\ge2$, and
form $D$ and the admissible primes from that $k$. We record the precise
additional inputs separately.

\begin{hypothesis}\label{hyp:short}
For $A\ge2$, $B=1$ and $j\ge12$, some prime of $U_j(A,B)$ has
multiplicity one or two.
\end{hypothesis}
This is OpenAI's repunit bound~\cite[Theorem~8.1]{Beal}.
We invoke it directly only for~\eqref{firstcount} and the
consequence about cube-full numbers, those for which every prime
divisor has multiplicity at least three. In~\cite[\S8]{Beal}
the positive classification combines this bound with earlier
work on the least prime divisor of the index. The classification
alone would not give the bound on multiplicities.

Let $\varphi$ denote Euler's totient with $\varphi(1)=1$.
For a positive integer $j$, let $w_j=j/2^{v_2(j)}$.

\begin{hypothesis}\label{hyp:hom}
For $A>|B|>0$ coprime and $j\ge12$ with odd part $w$ satisfying
$\varphi(w)/w>10/11$, a prime $\ell\nmid AB$ exists with
$\operatorname{ord}_\ell(A/B)=j$ and
$v_\ell(U_j(A,B))\in\{1,2\}$.
\end{hypothesis}
Only the second bound of Theorem~\ref{mult} uses this input.
Article~III~\cite[Theorem~1.1 and \S2]{III} supplies it under its
hypothesis $\mathcal D$. That route uses the single-mark comparison
and scalar bound~\cite[(4.3)--(4.4)]{Beal}, based on OpenAI's
absolute spectral estimates~\cite[Theorem~3.3]{Spectral},
the mean-height identity and the local estimates of
\cite[Lemmas~3.2, 4.1--4.2, 5.1--5.3, 6.1, 6.3--6.4]{Beal}.
The local rules are required at the nonrational dihedral marks
even for orderings where the distinguished term is not smallest. The prime in the
exact-order assertion does not divide $A-B$, so its multiplicities
in $A^j-B^j$ and $U_j$ coincide. We use no height inequality
directly in the flag argument.

\begin{theorem}\label{mult}
Write $F=F_{\mathbf d}(A,B)$. Under
Hypothesis~\ref{hyp:short}, for $B=1$ one has
\begin{equation}\label{firstcount}
 \omega_{1,2}(F_{>k})\ \ge\
 \#\{r\ \text{admissible}:r^{a_r}\ge12\}.
\end{equation}
In particular the flag count after deletion fails to be cube-full
whenever $k\ge11$. Under Hypothesis~\ref{hyp:hom}, for either
sign of $B$ one has
\[
 \omega_{1,2}(F_{>k})\ \ge\ \#(\mathcal R\cup\mathcal J),
\]
where
\begin{align*}
 \mathcal R&=\{r^b:r\ge13\text{ admissible},\ 1\le b\le a_r\},\\
 \mathcal J&=\{j\in\mathbb Z:\max(m,d/2)<j\le d,\ j\ge12,\
             \varphi(w_j)/w_j>10/11\}
\end{align*}
and $w_j$ is the odd part of $j$. Each index in the union is the
exact order of a prime counted on the left.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{mult}]
If $m\ge d/2$, the identity $F_{>k}=T_{>k}$ still holds. If
$m<d/2$, any admissible $r$ is greater than $d/2$ and $i_r=r$.
Then $U_r$ is again isolated in $F_{>k}$ since there is no other
multiple of $r$ up to $d$. Thus in either case the multiplicities
of every prime in $U_{r^{a_r}}$ are preserved. Apply
Hypothesis~\ref{hyp:short} separately to these factors and use their
disjoint supports. When $k\ge11$ the largest prime of $D$ is at least
thirteen.

For $r^b\in\mathcal R$ the totient ratio is at least $12/13>10/11$.
Take the prime $\ell$ given by Hypothesis~\ref{hyp:hom}.
Its order is $r^b$, so $\ell\ne r$. In the geometric sum
$U_{r^{a_r}}/U_{r^b}$ the number of terms is a power of $r$ and
hence prime to $\ell$. Reduction as in Lemma~\ref{isol} proves that
the valuation in $U_{r^{a_r}}$ is unchanged. For $j\in\mathcal J$
the prime given by the same hypothesis has rank $j>k$, cannot occur
in the denominator, and occurs in just one numerator term, namely
$U_j$. Distinct orders give distinct primes. The union avoids
counting the same order twice.
\end{proof}

\subsection{Counting odd valuations without a height input}
For $|q|\ge2$ let $F$ denote the absolute flag quotient, using
$(|q|,-1)$ when $q$ is negative. For a positive integer $M$ write
$\omega_{\rm odd}(M)$ for the number of primes with odd valuation in $M$.
\begin{corollary}\label{stmt:r6:11}
For $k\ge2$ let $\mathcal A$ consist of the admissible primes of the
block $I$. Then
\[
 \omega_{\rm odd}(F_{>k})\ \ge\
 \#\mathcal A-\mathbf{1}_{\{q=3,\ 5\in\mathcal A,\ v_5(D)=1\}} .
\]
For every integer $h\ge0$ one also has
\[
 \omega_{\rm odd}(F_{>h})\ \ge\
 \#\{p\text{ prime}:\max(m,d/2,h)<p\le d,\ p\ge3,\ (q,p)\ne(3,5)\}.
\]
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{stmt:r6:11}]
For $r\in\mathcal A$ the factor $U_{r^{a_r}}$ retains all its
valuations by Lemma~\ref{isol} after cancellation of $L_m$ when
$m\ge d/2$. For $m<d/2$ we have $r>d/2$ and $a_r=1$, so the
same conclusion follows because $r$ has no second multiple up
to $d$. Each index here is odd and at least three. Ljunggren's
theorem gives a nonsquare for every such factor except possibly
$U_5(3)$. Take one prime of odd multiplicity in each nonsquare.
Their ranks are powers of different primes and hence distinct.
For the second inequality take the factor $U_p$ for each prime
in the displayed interval. Every prime in it has rank $p$, occurs
in no denominator term and occurs in no other numerator term.
Deletion through $h$ leaves each of these valuations unchanged.
The same square theorem and uniqueness of the rank finish the proof.
\end{proof}

\subsection{Examples with different cutoffs}
The two sets in Theorem~\ref{mult} can overlap substantially.
Take $d=30$ and $m\le15$, so $k=15$. Under
Hypothesis~\ref{hyp:hom}, the indices in $\mathcal J$ are
\[
                   16,\quad17,\quad19,\quad23,\quad26,\quad29 .
\]
Indeed, the odd parts are $1,17,19,23,13,29$. Every other
index between $16$ and $30$ has an odd prime divisor at most $11$,
forcing a totient ratio at most $10/11$. The admissible primes
greater than $15$ in the block are $17,19,23,29$. Each contributes
its own index, so $\mathcal R\subseteq\mathcal J$. We obtain six
distinct primes of multiplicity at most two for every allowed
choice of the signed homogeneous parameters.

For $\mathbf d=(168,2)$ the cutoff is $k=2$ and the two indices
are $169=13^2$ and $170=2\cdot5\cdot17$. Both $13$ and $17$
are admissible since their respective cofactors are $1$ and $10$.
Thus $\mathcal R=\{13,17,169\}$. Only $169$ belongs to
$\mathcal J$, since the odd part of $170$ is divisible by five.
Here the union detects two orders far below $d/2$ that the
criterion based on $\mathcal J$ alone would miss.

\section{Deletion through a variable terminal rank}\label{sec:terminal}
Instead of deleting through the canonical cutoff $k$, let $K$ be
an arbitrary nonnegative integer with $K<d$ and set
\[
       h=\max\{m,\lfloor d/2\rfloor,K\},\qquad H=d-h .
\]
Every prime of rank $j>h$ divides just $U_j$ in the numerator
of the flag and no denominator term. This observation permits
two different conclusions. The first concerns parity for specific
base classes. The second concerns the entire product of the
primes of valuation one, uniformly for all homogeneous bases.

\subsection{A rational-base obstruction}
The companion paper~\cite[Theorem~3.2]{VIII}
uses Hilbert reciprocity to prove that, for each prime $p\ge5$,
a rational dyadic unit $x$ satisfying $y^2=\Phi_p(x)$
must have $x\equiv-1\pmod4$. We use only this uniform assertion,
which precedes any index-specific calculation.

\begin{theorem}\label{th:parity}
For coprime integers $A>|B|>0$ suppose that either
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A,B$ are odd and $A\equiv B\pmod4$, or
\item $v_2(AB)$ is one or two.
\end{enumerate}
Then
\[
 \omega_{\rm odd}(F_{>K})\ge
     \#\{p\text{ prime}:h<p\le d,\ p\ge5\}.
\]
In particular for all sufficiently large $d$, a nonsquare
survives whenever $h<d-d^{.525}$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:parity}]
Fix a prime $p$ in the displayed interval. All primes of $U_p(A,B)$
have rank $p$, including $p$ itself if $p\mid A-B$.
The factor survives intact by the observation above.
If it were a square, division by $B^{p-1}$ would give a rational
point on $y^2=\Phi_p(x)$ at $x=A/B$.
In case (i) the cited congruence contradicts $x\equiv1\pmod4$.
In case (ii) exchange $A$ and $B$ if needed, so $v_2(x)=1$ or $2$.
In the first case $\Phi_p(x)\equiv3\pmod4$, and in the second
$\Phi_p(x)\equiv5\pmod8$. Neither is an odd square. Thus each
$p$ contributes a prime of odd valuation. Distinct ranks give
different primes. The last assertion uses the prime in
$[d-d^{.525},d]$ supplied by Baker, Harman and Pintz~\cite[Theorem 1]{BHP}.
\end{proof}

For example the result applies to $A/B=13/5$ and to $A/B=14/9$.
The sufficient interval length above simply records the consequence
of a published theorem. Any shorter interval guaranteed to contain
a prime works on the same terms. In particular the claimed
$0.52$ exponent of Li~\cite{Li} would replace $0.525$ if that
input is used.

\begin{proposition}[Even ranks]\label{r6:even}
For odd bases there is also a complementary result at even ranks.
Write $x=A/B\in\mathbb Z_2^\times$. Suppose
$x\equiv-1\pmod4$, and take any prime $p\ge5$ with $h<2p\le d$.
Then rank $2p$ supplies a prime of odd multiplicity provided
\begin{equation}\label{eq:evenrank}
  p\nmid A+B\qquad\text{or}\qquad
  \bigl(x\equiv3\pmod8\ \text{and}\ p\equiv3\pmod4\bigr).
\end{equation}
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{r6:even}]
Indeed consider
$V=\Phi_{2p}(A,B)=\Phi_p(A,-B)$.
If $p\nmid A+B$ then $V$ is a nonsquare by the untwisted
congruence of~\cite{VIII} at $-x\equiv1\pmod4$.
If $p\mid A+B$, then $v_p(V)=1$ by binomial expansion,
and the second alternative excludes a square $V/p$ by the
normalized congruence $-x\equiv1\pmod8$ required for such a
square. In either case the part prime to $p$ is a nonsquare.
It is odd, and each of its prime divisors $\ell$ has order
$p$ for $-A/B$, hence order $2p$ for $A/B$. Since $\ell$
does not occur at a proper divisor of $2p$, its valuation in
$V$ is unchanged in $U_{2p}$ and therefore in $F_{>K}$.
\end{proof}

\begin{corollary}[Proportion of witnesses]\label{r6:pnt}
Write $x=A/B$. Allow $m,K$ and the coprime bases to vary with $d$,
subject to $A>|B|>0$ and $h=\max\{m,\lfloor d/2\rfloor,K\}
=\lfloor\alpha d\rfloor$ with $1/2\le\alpha<1$ fixed. Then

\[
 \liminf_{d\to\infty}
  \frac{\omega_{\rm odd}(F_{>K})\log d}{d}
  \ \ge\ (1-\alpha)
  \begin{cases}
  1 & \text{in either case of Theorem~\ref{th:parity}},\\
  1/4& x\equiv3\pmod8,\\
  1/2& A,B\text{ odd and }\log A=o(d).
  \end{cases}
\]
Each line is a separate bound.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{r6:pnt}]
Apply the prime number theorem in arithmetic progressions.
Theorem~\ref{th:parity} gives the first line by counting
$p\in(h,d]$. For the other two bounds use Proposition~\ref{r6:even}.
Distinct ranks yield distinct prime witnesses. In the second line count primes
$p\equiv3\pmod4$ in $(h/2,d/2]$. In the last line the case
$x\equiv1\pmod4$ was already covered. Otherwise exclude the
primes dividing $A+B$ from this half-sized interval, now with
no congruence restriction on $p$. Their number is at most
$\log(2A)/\log(h/2)=o(d/\log d)$ since their product divides
the nonzero integer $A+B$. These arguments allow both bases to vary.
\end{proof}

\begin{remark}[Rank versus order at integral bases]
In the signed integral case the prime-index argument following
Theorem~\ref{mult} applies at every $p\ge7$, irrespective of
congruences. When $q\equiv1\pmod p$, the prime $p$ itself has
rank $p$ and valuation one in $U_p(q)$, even though its
multiplicative order is one. This adds the entire prime-index
contribution to the uniform count in the initial argument of
Article~X~\cite{X}. More precisely, fix $1/2\le\alpha<1$,
$m\le\alpha d$ and $K=\lfloor\alpha d\rfloor$. The prime
indices alone contribute $(1-\alpha+o(1))d/\log d$ by the prime
number theorem. For each fixed $i\ge2$, take ranks $j=2^ip$
in $(\alpha d,d]$ with $p\ge7$ and $p\not\equiv1\pmod{2^i}$.
The factor $U_p(-q^{2^{i-1}})=\Phi_j(q)$ is a nonsquare by
\cite[Proposition 1]{BL}. None of its primes equals $p$,
since $q^{2^{i-1}}\equiv-1\pmod p$ would force order $2^i$.
Every prime divisor therefore has order $j$ for $q$.
Indeed $-q^{2^{i-1}}$ has order $p$ modulo this prime, so
$q^{2^{i-1}}$ has order $2p$. Its prime divisors are odd
because $p$ is odd. These exact-order primes keep their entire
valuation in $F_{>K}$. For fixed $i$ the prime number theorem
in arithmetic progressions gives a further
$(1-\alpha)2^{-i}(1-2^{1-i})$ in the lower limit after
normalization by $d/\log d$. Sum to a fixed cutoff and then let
that cutoff tend to infinity. Since
$\sum_{i\ge2}2^{-i}(1-2^{1-i})=1/3$, this proves the constant
$4(1-\alpha)/3$ by the classical square theorem alone.
The companion refinement in~\cite{X} also uses the normalized
congruence of~\cite{VIII} to include more even indices.
\end{remark}

\subsection{The full logarithmic weight of the simple primes}
For an integer $W\ge1$ put $S_1(W)=\prod_{v_\ell(W)=1}\ell$.
An empty product is one. Throughout this subsection we assume
ordinary rational $abc$, in the following precise form. For each
$\epsilon>0$ and all coprime positive integers $u+v=w$,
\[
  \log\operatorname{rad}(uvw)\ge (1-\epsilon)\log w-O_\epsilon(1).
\]
Here $\operatorname{rad}$ is the product over distinct prime
divisors. See~\cite{ABC} and the verification record~\cite{CheckABC}.
We do not need a quantitative rate, the positive
Nagell--Ljunggren classification or a dihedral height estimate.

\begin{theorem}\label{th:mass}
Assume the stated rational $abc$ inequality. Fix $c>0$. For
$H\ge c\log\log\log d$ and $d\to\infty$, uniformly in the
composition, cutoff and coprime signed homogeneous parameters,
all but $o(H)$ ranks $h<j\le d$ supply a prime of valuation
exactly one in $F_{>K}$. In particular, even after changing
arbitrarily the valuations at primes of rank at most $h$ and
at another $o(H)$ ranks, an integral result cannot be a proper power.

If $K=h$, one has the stronger asymptotic
\begin{equation}\label{mass}
 \log S_1(F_{>K})\sim\log F_{>K}
   \sim \log A\sum_{K<j\le d}\varphi(j)\gg_c Hd\log A .
\end{equation}
When $H/\log\log\log d\to\infty$ and $H=o(d)$,
the final main term is asymptotic to $(6/\pi^2)Hd\log A$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:mass}]
For each $j>h$ write $P_j$ for the product of the primes of
exact order $j$ in $A/B$ that occur to exponent one in $A^j-B^j$.
Apply the uniform short-progression theorem of the revised
Article~III~\cite{III} to the consecutive integers in $(h,d]$.
It gives $\log P_j\ge\tfrac12\varphi(j)\log A$ off $o(H)$
indices. Every such prime has rank $j$ and survives exactly once
by the first observation of this section. Removing a further
$o(H)$ ranks leaves $(1-o(1))H$ available ranks, giving the
first conclusion.

Here are the details for the mass estimate. If $K=h$, one has
\[
   \prod_{j=K+1}^d P_j\ \mid\ S_1(F_{>K})\ \mid\ F_{>K}
       \ \mid\ \prod_{j=K+1}^d\Phi_j(A,B).
\]
Indeed, if a retained prime has rank $j>K$, its only index in
the numerator is $j$. It divides none of the factors of $U_j$
with index properly dividing $j$, so its full power lies in
$\Phi_j(A,B)$. This also covers the rank-$j$ prime $j$ when
$j\mid A-B$. For every $j>K$ the deficit estimate of~\cite{III}
gives, uniformly as $d\to\infty$,
\[
 \log P_j=\varphi(j)\log A+o(d\log A),\qquad
 \log\Phi_j(A,B)=\varphi(j)\log A+O(\sqrt d\log A).
\]
For clarity, the first error comes from bounding the repeated
part of $A^j-B^j$ by twice its logarithmic excess over its radical,
then applying $abc$. The second follows from the at most
$2\sqrt j$ terms in M\"obius inversion, each with logarithmic
error at most $\log A$.
The same short-progression theorem gives
$\sum_{j=K+1}^d\varphi(j)/j\gg_c H$. Since $j>d/2$, the
combined errors are negligible compared with the main term.
This proves~\eqref{mass}. For the last assertion the progression
has step one, so the mean of $\varphi(j)/j$ tends to
$\prod_p(1-p^{-2})=6/\pi^2$ by~\cite{III}. In the stated
range $j/d=1+o(1)$ uniformly, giving the claimed constant.
\end{proof}

For example a flag with $m\le d-\lceil\log\log\log d\rceil$
allows deletion through $d-\lceil\log\log\log d\rceil$ for
all sufficiently large $d$ under rational $abc$. This assertion
is asymptotic. It gives no numerical threshold for $d$.

\section{Simultaneous powers and radical extensions}\label{sec:sum}
Deleting ranks independently in each dimension still leaves
a common family of valuation tests. We first give the formal
argument. It separates the strength needed to rule out squares
from that needed to obtain independence at every exponent.

\subsection{A triangular criterion}
Let $K$ be a number field, $I$ any subset of the positive integers
and $b_n\in K^\times$ for $n\in I$. Use additive prime ideal
valuations with value group $\mathbb Z$. Suppose there are disjoint
finite sets $\mathcal P_n$ of finite primes with
\begin{equation}\label{e:tri}
 v_{\mathfrak p}(b_j)=0
 \quad(\mathfrak p\in\mathcal P_n,\ j<n,\ j,n\in I).
\end{equation}

\begin{lemma}\label{lem:tri}
If for each $n$ the gcd of the valuations of $b_n$ at
$\mathcal P_n$ is one, then the $b_n$ form a basis of a free
direct summand of $K^\times$. In particular, for $e\ge2$ and
finitely supported integers $a_n$,
\[
  \prod_{n\in I} b_n^{a_n}\in K^{\times e}
       \quad\Longleftrightarrow\quad e\mid a_n\ \text{for every }n.
\]
If at each $n$ the gcd is merely prime to a fixed $e$, the same
equivalence holds for that $e$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:tri}]
When the gcd is one take an integral combination $l_n$ of the
valuations at $\mathcal P_n$ with $l_n(b_n)=1$. The map
$l=(l_n)_n$ takes values in $\bigoplus_I\mathbb Z$ because a
nonzero element has finite valuation support. Compose it with
the map $B$ sending the $n$th standard vector to $b_n$.
The endomorphism $lB$ is upper triangular with unit diagonal.
On each finite initial segment it is invertible over $\mathbb Z$,
and the inverses agree on nested initial segments by uniqueness.
Hence $(lB)^{-1}l$ is a left inverse to $B$. It annihilates every
element supported away from the union of the $\mathcal P_n$.
This proves the splitting and divisibility assertion. For the last
claim use the same construction modulo $e$ with diagonal one,
which is possible by B\'ezout.
\end{proof}

\begin{theorem}\label{t:primefamily}
Fix a signed integer $q$ with $|q|\ge2$. In each prime dimension
$p\ge7$ choose an arbitrary nontrivial composition of $p$, and
let $b_p$ be its absolute flag value, multiplied by any nonzero
rational number supported at primes of rank below $p$. The $b_p$
have independent square classes over $\mathbb Q$. For $q\ge2$,
under Hypothesis~\ref{nl} they form a basis of a free direct
summand of $\mathbb Q^\times$. The same assertions hold on
adjoining any dimensions $p^a$ with $p\ge7$ prime, $a\ge2$
and $p\nmid q-1$, with the corresponding rank cutoff $p^a-1$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{t:primefamily}]
In dimension $n=p$ every prime of $U_p(q)$ has rank $p$. In
dimension $n=p^a$, $a\ge2$, use instead
\[
        \Phi_{p^a}(q)=U_p(q^{p^{a-1}}).
\]
Here $p$ cannot divide the value since modulo $p$ the polynomial
$\Phi_{p^a}(T)$ is $(T-1)^{\varphi(p^a)}$. Any other prime dividing
it has order exactly $p^a$, by the separability of $T^{p^a}-1$
in its residue field. Thus in either case the full support of
the indicated value has rank $n$. Every such valuation is preserved
in dimension $n$, since only the top numerator term contains it,
and it is absent from smaller dimensions even after the allowed
changes. This is~\eqref{e:tri}. Ljunggren's theorem in the signed
form recalled above gives an odd valuation in each set. For $q\ge2$
Hypothesis~\ref{nl} gives gcd one, since a larger gcd would make
the displayed value or $U_p(q)$ a perfect power. Apply
Lemma~\ref{lem:tri}.
\end{proof}

\begin{theorem}[Binary carries at arbitrary rational bases]\label{t:binary}
Return to coprime $A>|B|>0$ and a flag of dimension $d$.
For $j=2^a$, $a\ge3$, put
\[
      C_j=\lfloor d/j\rfloor-\sum_i\lfloor d_i/j\rfloor.
\]
Every such $j>K$ with $j(j+1)>d$ and $C_j$ odd contributes a
distinct prime of odd valuation to $F_{>K}$. Thus if $d\ge8$ and
$J$ is the largest power of two at most $d$, then
$\max(m,K)<J$ suffices for a nonsquare, with no local condition
on $A,B$. For fixed $A,B$, choose one such flag and cutoff
in each interval $[2^a,2^{a+1})$, $a\ge3$. The retained integers
have independent rational square classes.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{t:binary}]
The odd part of
\[
 \Phi_j(A,B)=A^{j/2}+B^{j/2}=u^4+v^4,\qquad
 u=A^{j/8},\quad v=|B|^{j/8}
\]
is never a square. For both $u,v$ odd the two-adic order is one,
and equality to $2z^2$ gives
$z^4-(uv)^4=((u^4-v^4)/2)^2$, forbidden by Fermat's right
triangle theorem, as in~\cite[Remark~1.5.1]{Hel}. For opposite
parities recall the descent. Take a solution $u^4+v^4=z^2$
with minimal positive $z$ and interchange variables here to take
$v$ even. The pair is coprime by minimality. Parametrize
$u^2=M^2-N^2$, $v^2=2MN$, $z=M^2+N^2$, with $M,N$ coprime.
Then $M$ is odd by the first equality modulo four, so $M=b^2$
and $N=2c^2$. Parametrizing the primitive triangle with legs
$u,N$ gives $N=2st$, $M=s^2+t^2$ with $s,t$ coprime.
Since $st=c^2$, both are squares, giving a smaller solution
with hypotenuse $b<z$.

Choose an odd prime $\ell$ of odd valuation in the factor.
The relation $(A/B)^{j/2}\equiv-1\bmod\ell$ gives exact order
$j$, so $\ell\ge j+1$. In a geometric sum at a multiple $ij\le d$
its valuation equals that at $j$, since the additional quotient
reduces to $iB^{j(i-1)}\ne0$ modulo $\ell$ by $i<j+1$.
At $j$ the full valuation lies in $\Phi_j$. Counting the
multiples proves the assertion with $C_j$, and distinct ranks give
distinct witnesses. For $j=J$ the carry is one. All earlier
intervals have dimension smaller than $J$, so the last assertion
follows from Lemma~\ref{lem:tri} modulo two.
\end{proof}

\subsection{All large dimensions and algebraic bases}
We state precisely the additional input used to pass to every
index. Put $K=\mathbb Q(\gamma)$, $D=[K:\mathbb Q]$ for
$\gamma\ne0$ algebraic and not a root of unity. Let $h(\gamma)$ denote
the absolute logarithmic height. Define
\[
 \mathcal P_n(\gamma)=
 \{\mathfrak p:v_{\mathfrak p}(\gamma)=0,\
    \operatorname{ord}_{\mathfrak p}(\gamma)=n,\
    v_{\mathfrak p}(\gamma^n-1)=1\}.
\]
The order is in the residue field. The moving-degree estimate of
the revised Article~III~\cite{III} yields, for fixed $0<\beta<1$,
as $n\to\infty$ with $D\le n\exp(-(\log n)^\beta)$,
\begin{equation}\label{e:fields}
 \frac1D\sum_{\mathfrak p\in\mathcal P_n(\gamma)}
                  \log \mathrm N\mathfrak p
       =(1+o_\beta(1))\varphi(n)h(\gamma)
\end{equation}
uniformly in $\gamma$. We use~\eqref{e:fields} as a hypothesis.
The input to that argument is the third conjunct of the
Alp\"oge--Anonymous--Claude field inequality~\cite{fields},
with the independent verification record~\cite{fieldchecks}.
This is stronger quantitative information than the rational
$abc$ input in Theorem~\ref{th:mass}. The published checks
concern the external Lean statement. They do not verify the
translation into~\eqref{e:fields} or the deductions here.

For a prime where $\gamma$ is a unit, define its rank to be
the least $j$ with $U_j(\gamma)\equiv0$ there. This is the
order of $\gamma$ unless $\gamma$ reduces to one, when the rank
is the residue characteristic.

\begin{theorem}\label{t:allflags}
Assume~\eqref{e:fields}. There is a threshold $N_\beta$ independent
of the field and base. Use all indices
\[
 I=\{n\ge N_\beta:D\le n\exp(-(\log n)^\beta)\}.
\]
For every $n\in I$ take
\[
 b_n=c_n\Phi_n(\gamma)
            \prod_{1\le j<n}\Phi_j(\gamma)^{a_{nj}},
           \qquad a_{nj}\in\mathbb Z,
\]
where $c_n\in K^\times$ has zero valuations at all primes with
$\gamma$ a unit and rank at least $n$. Then the $b_n$ freely
generate a direct summand of $K^\times$. Each prime of
$\mathcal P_n(\gamma)$ has valuation one in $b_n$ and the full
set has the weight~\eqref{e:fields}. In particular one can choose
independently in each dimension any nontrivial Gaussian multinomial
evaluated at $\gamma$ and change all lower-rank valuations by such
a multiplier. For a rational base this includes deletion of all
primes of ranks below $n$ in the homogeneous flag.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{t:allflags}]
Take $N_\beta\ge3$ large enough that the absolute relative error
in~\eqref{e:fields} is below $1/2$. The right side is positive by
the height-zero criterion. At any prime in $\mathcal P_n(\gamma)$
the polynomial $T^j-1$ does not vanish at the reduction of
$\gamma$ for $j<n$. Its cyclotomic factors are integral there,
so each has valuation zero. The factorization of $T^n-1$ gives
valuation one for $\Phi_n(\gamma)$. Thus the sets satisfy
Lemma~\ref{lem:tri} with diagonal entries already equal to one.
For a flag, the exponent of $\Phi_j$ is the floor difference
in Lemma~\ref{rank}, which at $j=n$ equals one. Passing from a rational
parameter to the homogeneous expression changes only a sign and
a power of the denominator, whose primes are outside the tests.
The allowable changes include the inverse of the discarded part.
In a general number field one may instead delete at the level of
fractional ideals, with the same valuation argument in their free
abelian group. This avoids any requirement that a deleted ideal be
principal.
\end{proof}

In particular the result at the last rank alone applies with $H=1$.
For any finite set of indices in $I$ and nonempty terminal intervals
contained in $I$, each terminal rank above the largest increment
and half the dimension supplies the mass~\eqref{e:fields} for the
unmodified flag. Indeed at such a rank the only contributing term is
the corresponding geometric sum. There is no averaging over $n$ in
this deduction.

\begin{corollary}[Separate cyclotomic branches]\label{c:split}
Suppose in addition we use the full moving-degree estimate
of~\cite{III} with branch parameter $m$.
Fix $m\ge1$, write $E=K(\mu_m)$ and take every sufficiently
large $n$ divisible by $m$ with $Dm\le n\exp(-(\log n)^\beta)$.
Then all the values
\[
   \Psi_{n,\xi}(\gamma),\qquad
   \Psi_{n,\xi}(T)=
    \prod_{\substack{\operatorname{ord}(\eta)=n\\
                     \eta^{n/m}=\xi}}(T-\eta),
       \qquad \operatorname{ord}(\xi)=m ,
\]
together form a basis of a free direct summand of $E^\times$.
Here $\eta,\xi$ run over roots of unity. The threshold for $n$
is uniform in $m$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{c:split}]
These monic polynomials have coefficients in the integer ring
of $E$ by Galois invariance. At every pair $(n,\xi)$ the
branch estimate gives a positive total weight, asymptotic to
$\varphi(n)h(\gamma)/\varphi(m)$, of primes of $E$ of order $n$
and valuation one for $\gamma^n-1$ with
$\gamma^{n/m}\equiv\xi$. The residue characteristic is prime to
$n$, so different $m$th roots remain different. Since
$\Psi_{n,\xi'}$ divides $T^{n/m}-\xi'$ over the integer ring,
no other branch at $n$ can vanish there. All smaller indices are
excluded by order. The factorization of $T^n-1$ thus gives
a unit diagonal and permits arbitrary ordering inside each
finite block of branches in Lemma~\ref{lem:tri}.
\end{proof}

\subsection{An infinite family of Kummer extensions}
For comparison, Perucca, Sgobba and Tronto~\cite[Theorem~1.1]{PST}
study degrees for any fixed finite tuple of independent elements.
Here an integral splitting for every finite subtuple gives one
bound on the image, independent of both the radical levels and
the size of the tuple. The following argument uses ordinary Kummer
duality and the commutativity of the cyclotomic Galois group.

\begin{corollary}\label{c:kummer}
Suppose the $b_n$ form the basis of a free direct summand as
above. Put $w=|\mu(K)|$ and $C=K(\mu_\infty)$. Choose compatible
roots and a compatible system of primitive roots of unity. For
$L=C(b_n^{1/e}:n\in I,\ e\ge1)$ the natural Kummer image satisfies
\[
 w\prod_I\widehat{\mathbb Z}
       \ \subseteq\ \operatorname{Gal}(L/C)
       \ \subseteq\ \prod_I\widehat{\mathbb Z}.
\]
For $K=\mathbb Q$ the first inclusion is equality, with $w=2$.
In particular, for any finite subcollection of rational $b_n$
and any positive root orders $e_n$ the degree over $C$ is exactly
$\prod_n(e_n/\gcd(e_n,2))$, with the division taken factor by factor.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{c:kummer}]
Fix a finite set of coordinates and a common level $e$. An
annihilating character of the image modulo $e$ has coefficients
$a_n$ with $\prod b_n^{a_n}=y^e$ for some $y\in C^\times$.
Indeed the product of the corresponding chosen roots to those
powers is fixed precisely in this case, as $C$ contains $\mu_e$.
For $\sigma\in G=\operatorname{Gal}(C/K)$ put
$z_\sigma=\sigma y/y\in\mu_e$ and let $\chi$ denote the
cyclotomic action modulo $e$. Commutativity gives
\[
 z_\sigma^{\chi(\tau)-1}=z_\tau^{\chi(\sigma)-1}
          \qquad(\sigma,\tau\in G).
\]
The common gcd of $e$ and all $\chi(\tau)-1$ is $g=\gcd(w,e)$,
since the fixed subgroup of $\mu_e$ has this size. Taking a
B\'ezout combination on the two sides gives a $\xi\in\mu_e$ with
$z_\sigma^g=\sigma\xi/\xi$ for every $\sigma$. Thus
$y^g/\xi\in K^\times$, and $\prod b_n^{ga_n}\in K^{\times e}$.
The splitting forces $e\mid ga_n$ for all $n$. The character
therefore kills the subgroup of multiples of $w$. Finite abelian
duality gives the first inclusion at each finite set and level.
The image is compact, so the finite inclusions imply the asserted
one in the inverse limit. For rational $b_n$, every square root
lies in $\mathbb Q(\mu_\infty)$ by Kronecker--Weber. The image
therefore lies in the multiples of two, proving equality.
Projection to the specified levels gives the degree.
\end{proof}

\section{Conclusions}
For every interior flag the primes of rank greater than $k$
already obstruct a square. Under the positive Nagell--Ljunggren
classification they obstruct every proper power. The three
remaining values therefore occur at the projective boundary.
The obstruction for an interior flag survives arbitrary changes
to the valuations at primes of rank at most $k$. The isolation
argument also counts distinct surviving primes under the stated
multiplicity hypothesis. For signed specializations, Ljunggren's
theorem suffices to rule out squares. The final section gives
independence across dimensions. The single terminal rank is enough
under~\eqref{e:fields}. Removing this quantitative input from
the single-rank assertion and removing the classification hypothesis
for odd powers in all dimensions remain open here.

\section{Code and reproducibility}
The computational supplement~\cite{data} is identified by Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
Paths in this section are relative to \path{VII/}. From the
archive root run \texttt{bash run.sh --check VII} with Python
assertions enabled.

The proof uses only the finite cases enumerated
in the text. The variable-cutoff arguments in
Section~\ref{sec:terminal} and the splitting and division-field arguments in Section~\ref{sec:sum} need no additional computations. As a further check, \path{check.py} reconstructs
the exceptional blocks by trial division and the ranks of their
surviving primes. Its two sample loops test $11\,025$ blocks and
$9\,348$ positive flag parameters, together with $9\,120$ negative
nonprojective cases. For a positive integer quotient the loop
removes the full low-rank part by repeated gcds and checks powers
by integer bisection. For negative parameters the test concerns
squares of absolute values. The samples are illustrations and
supply no general repunit hypothesis.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.

\end{document}